%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsfonts,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{hyperref}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15

\definecolor{sea}{HTML}{006660}\definecolor{ink}{HTML}{162E42}
\hypersetup{colorlinks,linkcolor=sea,urlcolor=sea,citecolor=sea,
pdfauthor={Daniel Kanaan},pdftitle={Convex polytopes from edge lengths and normal cone masses}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\begin{document}
{\raggedright\noindent\color{ink}\fontsize{22}{25}\selectfont\bfseries
Convex polytopes from edge lengths and normal cone masses\par}
\medskip
\noindent{\color{sea}\sffamily\bfseries Daniel Kanaan}\hfill\textit{25 December 2026}
\begin{abstract}
A graph isomorphism between convex three-dimensional polytopes that preserves corresponding edge lengths and angular defects extends to a Euclidean isometry. This answers a question of Martin Winter. In arbitrary dimension we obtain the same reconstruction from edge lengths and normal cone probabilities. The analytic input is a strict curvature criterion for Gaussian assignment at prescribed masses. Along a segment of Gram matrices, the second derivative is strictly negative at every interior point if any squared distance on the positive support changes, even when the whole segment is rank deficient. A uniform estimate controls the change of a diagonal whose initial interface area is zero. A separate Lean formalization verifies the main results.
\end{abstract}

\section{What the edge graph determines}
A quadrilateral can change shape with all four sides fixed. Winter
\cite{Winter} asks whether knowing the total angle around each
vertex removes this freedom on the boundary of a convex polyhedron.
Triangulating a face with more than three vertices would require
diagonal lengths that are absent from the data. Our proof recovers
them from a Gaussian comparison. We keep the given correspondence throughout. Polytopes are nonempty and bounded,
and labels list the extreme points once each. Edges are all one-dimensional
faces, including the whole segment in dimension one.

\begin{theorem}[Reconstruction]\label{main}
Let $X=(x_i)$ and $Y=(y_i)$ be vertex lists of full-dimensional convex
polytopes in $\mathbb R^3$. Suppose their labelled edge graphs
coincide, corresponding edges have equal lengths and at every vertex
the two angular defects agree. Then there is a Euclidean isometry
$U$ with $U(x_i)=y_i$ for all $i$.
\end{theorem}

For a polytope in any dimension, let $p_i$ be the probability that a
standard Gaussian linear functional, in orthonormal coordinates on
its affine hull, has its unique maximum at vertex $i$. These are the normalized solid
angles of the outer normal cones. They are positive since each vertex
can be strictly exposed.

\begin{theorem}[Normal cones]\label{normal}
For polytopes in arbitrary finite dimensions, equality of labelled
edge graphs, edge lengths and the probabilities $p_i$ implies equality
of every labelled distance and hence an isometry of affine hulls.
\end{theorem}

\begin{proof}[Theorem~\ref{main} from Theorem~\ref{normal}]
At vertex $i$ the outer normal cone cuts out a convex spherical
polygon contained in an open hemisphere. Its vertices are the unit
normals $n_B$ to the incident facets. In the tangent plane $n_B^\perp$,
the inequalities for the tangent cone are
$u\cdot(x_j-x_i)\le0$ for the vertices $x_j$ of $B$, since the
remaining inequalities are strict at $n_B$. This is the polar of the
planar angle $\theta_{B,i}$ of $B$, so has angle $\pi-\theta_{B,i}$.
Spherical excess and rotational invariance give the angular defect
\[
 4\pi p_i=2\pi-\sum_{B\ni i}\theta_{B,i}.
\]
See also \cite[Theorem~2 and Section~2.2]{BG}. The affine hulls are
the entire space. The isometry may reverse orientation.
\end{proof}

\paragraph{Why the weights matter.}
Winter's Theorem~3.2 in \cite{Metric} uses Wachspress weights.
Substituting normal probabilities directly can fail. For example,
take the eight points $(su+tv+rw)/2$ for all eight choices of signs $s,t,r$,
unit $u,v,w$, $w\perp u,v$, and $u\cdot v=a\in(0,1)$.
At $a=1/2$ the normal probabilities are $1/6$ when $st=1$ and
$1/12$ otherwise, by the face angles. With these weights held fixed,
the barycentre stays zero and the weighted mean square radius is
$3/4+a/6$. It increases as $a$ increases, although all edges keep
length one. The defects change.
\section{Gaussian comparison and its equality case}
\input{analytic}
\begin{proof}[Theorem~\ref{normal} from Theorem~\ref{diagthm} and \eqref{diagsupport}]
The result for one point or a segment follows directly.
For a lower-dimensional affine hull, projection of an ambient standard
Gaussian onto its direction space has the required standard law there.
Thus ambient Gaussian scores give the stated probabilities. Write $K_X=XX^\top$, $K_Y=YY^\top$.
Zero prices at $X$ give masses $p$, so are optimal by convexity.
Every edge is exposed and thus gives a strict two-way maximum.
Conversely two maximizing vertices alone expose their segment as a face.
By relative openness and the triple-tie property these pairs are exactly
the positive-area interfaces. Hence \eqref{diagsupport} gives, for $0\le s\le1$,
\[
 F_p((1-s)K_X+sK_Y)\le F_p(K_X).
\]
Reversing the lists yields $F_p(K_Y)=F_p(K_X)$.
Strict concavity would contradict this upper bound. Hence all distances
agree. Equal centered Gram matrices give an isometry of the spans of
the centered lists. Indeed the squared norm of any linear combination
of the centered vectors is the same on both sides, so the map on
generators respects every relation. Translating back gives the unique
affine isometry taking each vertex to its prescribed image.
\end{proof}
\input{detect}

\paragraph{The four-site example.}
Take $(\sigma u+\tau v)/2$ for $\sigma,\tau=\pm1$, unit $u,v$ and
$u\cdot v=r\in(-1,1)$. The Gram matrix is affine in $r$ with rank two
on a three-dimensional centered space. At $r=0$ and equal masses the
cells are quadrants. Only sides of length one contribute to
\eqref{diagsupport}, although the squared diagonals are $2\pm2r$.
\input{quantitative}

\begingroup
\setlength{\parskip}{1pt}
\newcommand{\shorthead}[1]{\par\addvspace{7pt}\noindent\textbf{#1}\enspace}
\shorthead{Zero masses.}
For a probability vector allowing zeros take an infimum. Delete
all zero-mass labels. This can only decrease the maximum, and sending the
deleted shifts to $-\infty$ recovers the restricted value by dominated
convergence between the restricted and initial maxima. Apply
Theorem~\ref{diagthm} on the positive support. If all its distances
are fixed then the value is constant, including for one label.
Otherwise the strict sign holds at every interior point.
No transverse differentiability on the boundary of the cone is used.

\input{context}\endgroup
\input{credits}
\input{sources}
\end{document}

%% file: analytic.tex
Let $p_i>0$ with $\sum_{i=1}^m p_i=1$. For sites $v_i\in\mathbb R^N$,
write $K=VV^\top$, where the rows of $V$ are $v_i^\top$. With $G$
standard Gaussian, set
\[
 F_p(K)=\min_{b\in\mathbb R^m}
 \left(\mathbb E\max_i(v_i\cdot G+b_i)-p\cdot b\right),
 \qquad d_{ij}(K)=\ell_{ij}(K)^2=|v_i-v_j|^2.
\]
The unshifted Gaussian scores have covariance $K$. Translating all sites
adds a common centered score. Thus the value depends only on the squared
distances, since the centered Gram matrix is $-P(d_{ij})P/2$ for
$P=I-\mathbf1\mathbf1^\top/m$.

\begin{theorem}\label{diagthm}
Let $K_0,K_1$ be positive semidefinite and put
$f(s)=F_p((1-s)K_0+sK_1)$. Then $f$ is $C^2$ on $(0,1)$.
It is constant if the two squared-distance matrices agree.
Suppose henceforth that they differ.
For every $s\in(0,1)$ there exist $c_s>0$ and $0<\eta_s\le\min(s,1-s)$ such that
\begin{equation}\label{diagdeficit}
 f(s)-\tfrac12\big(f(s+h)+f(s-h)\big)\ge c_s h^2
 \qquad (0<|h|<\eta_s).
\end{equation}
In particular $f$ is strictly concave on $[0,1]$ and $f''(s)<0$
throughout $(0,1)$. For each such chord and interior base point there is
$\kappa_s>0$ with
\begin{equation}\label{tangent}
  f(s+t)\le f(s)+f'(s)t-\kappa_s t^2
  \qquad(-s\le t\le1-s).
\end{equation}
No uniformity over chords or base points is claimed.
\end{theorem}

The objective is unchanged by a common shift in $b$ and is bounded below
by $(\min_i p_i)(\max b-\min b)$, by keeping a term of largest shift.
This gives a minimum on $\mathbf1^\perp$. Sites that coincide may be
merged by summing their masses. Replacing all shifts within such a
class by their maximum preserves the pointwise maximum and can only
decrease the objective. Any prices on the classes lift to prices constant
within each class. Distinct sites have null pairwise ties.
Differentiating in each shift by dominated convergence gives winning
cells of masses $p_i$. Each cell has a strict winning point. In
particular, three collinear sites cannot tie simultaneously, since
the middle score would then be an affine interpolation of the other
two everywhere. All winning triple ties have codimension at least two.

For a winning partition $C$, let $A_{ij}(C)$ denote the interface area,
counted once with the standard Gaussian density against surface measure.
Along the open segment merge the permanent coincidences. These are
precisely the pairs coincident at both endpoints, since each $d_{ij}$
is nonnegative and affine. This merging preserves both endpoint
values. Continuity up to the endpoints follows by coupling all scores
through $K^{1/2}G$ in dimension $m$. The difference of the expected
maxima at any common shift is bounded by the expected norm of the
score difference.

%% file: detect.tex
\subsection{Where a changing distance can be detected}
Fix $0<s<1$ and realize $K=(1-s)K_0+sK_1$ after merging by
$v_i=(\sqrt{1-s}\,v_i^0,\sqrt{s}\,v_i^1)$ from endpoint realizations.
Write $N$ for the product dimension, $S_i(x)=v_i\cdot x+b_i$ for
optimal scores, $C$ for their partition and
$\Delta_{ij}=d_{ij}(K_1)-d_{ij}(K_0)$. A pair is active if
$A_{ij}(C)>0$, equivalently if exactly those two win somewhere,
by the triple-tie property and relative openness. The active graph
is connected. A generic segment between strict wins avoids winning triple
ties and changes winners only across ordinary interfaces.

\begin{lemma}\label{diagdetect}
If all active pairs have $\Delta_{ij}=0$ but some squared distance
changes, at some point the winning sites are precisely the four
vertices of a parallelogram. Its inactive diagonals have nonzero,
opposite changes in squared length.
\end{lemma}
\begin{proof}
Put $U=\operatorname{span}\{v_i-v_j\}$. Start at any $x$, choose a
winner $i$ and let $W$ be the span of differences to the other winners.
If $W\ne U$, take nonzero $d\in U\cap W^\perp$ with sign chosen so that
some $(v_k-v_i)\cdot d>0$. Move along $d$ by the least ratio
$(S_i(x)-S_k(x))/((v_k-v_i)\cdot d)$ over the positive denominators.
The ratio is positive. All winners persist and the span grows.
After finitely many steps the winners have convex hull $A$ parallel
to $U$. Each is a vertex, since a convex interpolation would also
interpolate its price at the tie and preclude every strict win.
A small move along an exposing vector selects precisely the vertices
of any nonempty face of $A$ (stay put for $A$). Thus its edges are active.

The quadratic form
\[
 Q(u_0,u_1)=-|u_0|^2/(1-s)+|u_1|^2/s
\]
takes the value $\Delta_{ij}$ on $v_i-v_j$. If $Q$ vanished on the
direction space of every two-face, it would vanish on $U$. Indeed
this holds on vertices and on edges by hypothesis. In a face of dimension
$k\ge3$ choose $k$ independent facet normals in its direction space,
which is possible by boundedness. Any two elements of the dual basis,
including a repeated element, lie in the kernel of a third normal.
On that facet direction space the polar form vanishes by induction.
This proves the assertion on every pair of basis elements.

Some difference in $U$ has nonzero $Q$, so on some two-face plane
the restriction of $Q$ is nonzero. Its null lines contain the edge
directions. There are at most two such lines for a nonzero binary
quadratic form and at least two since the edges span the plane.
Convexity allows at most one side in each oriented direction, and
closure requires both senses on each line. Thus the polygon is a
parallelogram. For the two edge vectors $u,v$ at a vertex,
$Q(u+v)=-Q(u-v)\ne0$ by polarization. Inactivity follows by hypothesis.
\end{proof}

%% file: quantitative.tex
\section{An interface inequality and derivatives on a chord}
We first establish the weak concavity and supporting inequality used
in the proof of Theorem~\ref{normal}. This part applies to every chord.
We may suppose that there are at least two labels after merging.

\subsection{An interface inequality}
For affine scores $S_i=r_i\cdot x+\beta_i$ with distinct slopes and
positive winning masses, let $\Sigma_{ij}$ be the strict two-way ties,
$\gamma$ the standard Gaussian density and
$d\mu_{ij}=\gamma\,d\mathcal H^{N-1}/|r_i-r_j|$ on $\Sigma_{ij}$.
Write $du_{ij}=u_i-u_j$ for differences in the label index,
and use the same convention for other fields. For $C^1$ fields $u$ of polynomial growth
together with their first derivatives,
\begin{equation}\label{diagtrace}
 \min_c\sum_{i<j}\int (du_{ij}+c_i-c_j)^2\,d\mu_{ij}
 \le \sum_{i<j}\int |\nabla_Tdu_{ij}|^2\,d\mu_{ij},
\end{equation}
where $\nabla_T$ denotes the tangential gradient on each interface.

Fix a cube $\Omega=(-R,R)^N$ and $\tau>0$. Put
$\pi_i=e^{S_i/\tau}/\sum_j e^{S_j/\tau}$, $q_i=r_i/\tau$,
$\bar q=\sum_i\pi_iq_i$ and $w_{ij}=\gamma\pi_i\pi_j$.
Work in $E_0=\mathbf1^\perp$, subtracting the common component pointwise.
With $W=\gamma(\operatorname{diag}\pi-\pi\pi^\top)$, put
\[
 \|u\|_*^2=\int_\Omega u^\top Wu
   =\sum_{i<j}\int_\Omega w_{ij}(du_{ij})^2,\qquad
 \mathcal E(u,g)=\sum_k\int_\Omega(\partial_k u)^\top W\partial_k g .
\]
For smooth $g$ with zero normal derivative on each face set
$R_{ij}=(-\Delta-\nabla\log w_{ij}\cdot\nabla)dg_{ij}$
and $Lg=\operatorname{proj}_{E_0}(\sum_j\pi_jR_{ij})_i$.
For any skew array $P$, its inner product with a difference $dh$
under the pair weights $\pi_i\pi_j$ is
$\sum_i\pi_i h_i\sum_j\pi_j P_{ij}$. Thus $d(Lg)$ is the pointwise
projection of $R$ onto differences. Integration by parts gives
$\langle u,Lg\rangle_*=\mathcal E(u,g)$.

Let $B$ be the covariance of $q$ under $\pi$ and set
$Z_{ij}=(\nabla g_i-\sum_l\pi_l\nabla g_l)\cdot(q_j-\bar q)$.
Since $-\nabla^2\log w_{ij}=I+2B$, integration by parts, commuting
each partial derivative with the scalar operator and integrating
again give, for $v=dg_{ij}$,
\[
 \int_\Omega w_{ij}R_{ij}^2
 =\int_\Omega w_{ij}\bigl(|\nabla^2 v|^2+
       \nabla v\cdot(I+2B)\nabla v\bigr).
\]
On each flat face $\partial_k v\,\partial_\nu\partial_k v=0$ by
the Neumann condition or its tangential derivative.
Taking the variance in the two indices successively gives
$\sum_{i<j}\pi_i\pi_j\nabla dg_{ij}\cdot B\nabla dg_{ij}
=\sum_{ij}\pi_i\pi_j Z_{ij}^2$.
Modulo differences, the drift $x+2\bar q-q_i-q_j$ leaves
$\nabla g_j\cdot q_i-\nabla g_i\cdot q_j$ in $R_{ij}$.
Centering both indices changes this skew part by a difference.
Thus $R_{ij}-d(Lg)_{ij}=Z_{ji}-Z_{ij}$, whose weighted row means
vanish. Subtracting the squared projection loss from the covariance
term leaves $\tfrac12\sum_{ij}\pi_i\pi_j(Z_{ij}+Z_{ji})^2\ge0$
pointwise. Hence $\|Lg\|_*^2\ge\mathcal E(g,g)$.

Subtract the best constant field in $\|\cdot\|_*$ from $u$ to get $u^0$.
On $H^1(\Omega;E_0)$ modulo constant vectors solve
$\mathcal E(g,h)=\langle u^0,h\rangle_*$ by Riesz. Indeed $W$ is
uniformly positive on $E_0$ for fixed $R,\tau$, so Poincaré gives
coercivity. The right side annihilates constants, hence every $H^1$
test is allowed. In particular $W^{-1}h$ is admissible, with inverse
on $E_0$. Using $W\partial_k(W^{-1}h)=\partial_k h-(\partial_kW)W^{-1}h$
gives the weak Neumann equation
\[
 -\Delta g=G:=u^0+\sum_k W^{-1}(\partial_k W)\partial_k g\in L^2.
\]
Testing with the product cosine basis gives
$\lambda_n g_n=G_n$ for the Neumann eigenvalues $\lambda_n$.
By Parseval $\sum_n\lambda_n^2|g_n|^2<\infty$, which controls all
second derivatives of the partial sums by orthogonality of the
differentiated modes. These smooth Neumann sums thus converge to $g$
in $H^2$. Both Green's formula and the bound for $L$ pass to the
limit since $L$ has bounded coefficients here. The weak equation
gives $Lg=u^0$ by density, so
$\|u^0\|_*^2=\mathcal E(u,g)\le\mathcal E(u,u)^{1/2}\|u^0\|_*$.

First exhaust space by cubes at fixed $\tau$. Then divide the inequality
by $\tau$ and send $\tau\downarrow0$. Over the plane $S_i(y)=S_j(y)$
write $x=y+\tau z(r_i-r_j)/|r_i-r_j|^2$. The volume element is
$\tau\,dz\,d\mathcal H^{N-1}(y)/|r_i-r_j|$.
Since $\pi_i/\pi_j=e^z$, we have $\pi_i\pi_j\le e^{-|z|}$. For almost
every $y$ the product tends to $e^z/(1+e^z)^2$ on the strict winning
part and to zero elsewhere. The former integrates to one in $z$.
Gaussian decay in the tangential coordinates and the exponential
bound in $z$ give convergence against continuous tests of polynomial
growth to the integrals for $\mu_{ij}$. At both limits the quadratic
coefficients in the constants converge to graph Laplacians invertible
on $E_0$, first by positivity of all pair weights and finally by
connectivity. Thus the minima converge too. This proves
\eqref{diagtrace} with full gradients.
To remove the normal derivatives, exhaust the strict interfaces by
compact subsets and use disjoint thin tubes avoiding all other closed
interfaces. In each tube replace $u_k(x)$ for $k=i,j$ by
$u_k(x)+\chi(x)(u_k(y)-u_k(x))$, with $y$ the orthogonal projection
and $\chi$ a smooth cutoff between zero and one equal to one near the
compact subset. Traces are unchanged, normal derivatives on the plane
are multiplied by $1-\chi$, and dominated convergence proves
\eqref{diagtrace}.

\subsection{Differentiating a winning cell}
For the related Laguerre-cell calculus see \cite{Kitagawa,deGournay}.
For Gaussian regularity including affinely dependent sites see
\cite[Section 5]{Quant}. We give the argument in the present setting.
Realize any chord by $r_i(t)=(\sqrt{1-t}\,v_i,\sqrt t\,w_i)$
after merging permanent coincidences. Use $N$ for the product dimension
and $\beta(t)$ for optimal shifts normalized by $\sum_i\beta_i(t)=0$.
Write $f(t)$ for its value and
$\Delta_{ij}=|w_i-w_j|^2-|v_i-v_j|^2$.
First vary the sites and shifts freely near distinct sites with positive
cell masses. Strict winning points persist. For a variation with
$h_i(x)=\dot r_i\cdot x+\dot\beta_i$ and $\phi=1$ or $x$, we have
\[
 \frac{d}{dt}\int_{C_i(t)}\phi\,\gamma\,dx
 =\sum_{j\ne i}\int_{\Sigma_{ij}}\phi\,dh_{ij}\,d\mu_{ij}.
\]
Indeed slice along a unit vector $e$ separating all slope projections.
The cell on each line is an interval, possibly empty or unbounded.
Almost every line misses all winning triple ties at the base point. On such
a line a nonempty interval has stable endpoint labels, and a strictly
empty interval stays empty locally. At its $ij$ endpoint the signed
outward speed along the line is $dh_{ij}/|(r_i-r_j)\cdot e|$.
Projection onto $e^\perp$ multiplies the area element by
$|(r_i-r_j)\cdot e|/|r_i-r_j|$, giving the formula.
Threshold speeds are locally bounded by a constant times one plus
the transverse norm. The symmetric difference on each line lies in
the union of the swept threshold intervals. Since $|\phi|\gamma$
is bounded along the line by a polynomial times a transverse Gaussian,
dominated convergence gives the derivative and its continuity, including
at changes of adjacency.

The price Jacobian of the masses is the graph Laplacian with weights
$\mu_{ij}^0=\mu_{ij}(\Sigma_{ij})$. It is positive definite on
$\mathbf1^\perp$. The normalized minimizer is therefore locally strict
and unique by convexity. On this subspace the implicit function theorem
gives optimal prices of class $C^1$ in the sites.

Gaussian integration by parts gives the cell moment
$M_i=\sum_{j\ne i}(r_i-r_j)\mu_{ij}^0$.
Along the chord stationarity gives $f'=\sum_i\dot r_i\cdot M_i
=\frac12\sum_{i<j}\mu_{ij}^0\Delta_{ij}$.
In differentiating the first sum, the fixed masses give
$\sum_i\dot r_i\cdot\dot M_i=\sum_{i<j}\int(dh_{ij})^2\,d\mu_{ij}$
by adding $\sum_i\dot\beta_i\,\dot p_i=0$.
Also $(r_i-r_j)\cdot(\ddot r_i-\ddot r_j)=-|\dot r_i-\dot r_j|^2$
by affinity of the squared distances. Splitting each velocity
difference into normal and tangential parts gives
\begin{equation}\label{diagsecond}
 -f''=\sum_{i<j}\frac{\mu_{ij}^0\Delta_{ij}^2}{4|r_i-r_j|^2}
       +\sum_{i<j}\int\bigl(|\nabla_Tdh_{ij}|^2-(dh_{ij})^2\bigr)\,d\mu_{ij}.
\end{equation}
The second sum is nonnegative by \eqref{diagtrace}, since fixed
masses give $\sum_{j\ne i}\int dh_{ij}\,d\mu_{ij}=0$.
This proves $C^2$ regularity and concavity in the interior.
For distinct initial sites the price map is continuous in the sites
also at $t=0$, so the weights converge there by the same slicing
argument. The extra Gaussian block integrates to one. The mean value
theorem on $[0,t]$ identifies $f'(0+)$ with the limit of $f'(t)$.
With $K$ the initial Gram matrix and $C$ the initial optimal
partition, concavity therefore gives for $0\le t\le1$
\begin{equation}\label{diagsupport}
 f(t)\le f(0)+t f'(0+),\qquad
 f'(0+)=\tfrac12\sum_{i<j}\frac{A_{ij}(C)}{\ell_{ij}(K)}\Delta_{ij}.
\end{equation}
This support inequality also appears in \cite[Section 6, (12)--(13)]{Quant}.
It applies to an arbitrary positive semidefinite endpoint.

\section{A quantitative test at a fourfold tie}

\begin{lemma}\label{diagopen}
Let $C$ be the winning partition of distinct sites $v_i$ with Gram matrix
$K$ and shifts $\beta_i(0)$. Let $p_i>0$ be its Gaussian cell masses.
Suppose precisely four sites win at $x_0$ and form a nondegenerate
parallelogram. Fix a diagonal $ab$.
For any positive semidefinite $H$ with $\ell_{ij}(H)\le\ell_{ij}(K)$
on every active pair of $C$, put $D=F_p(K)-F_p(H)$.
Then $D\ge0$, and for a constant $C_*>0$ independent of $H$,
\begin{equation}\label{diagcost}
 |d_{ab}(H)-d_{ab}(K)|\le C_*\sqrt D.
\end{equation}
\end{lemma}

\begin{proof}
Take $f(t)=F_p((1-t)K+tH)$, and use the notation above for this
chord, so $\Delta_{ij}=d_{ij}(H)-d_{ij}(K)$.
Equation \eqref{diagsupport} gives $f(t)\le f(0)$ and $D\ge0$.
We first obtain bounds on a ball of fixed radius. We then choose
this radius and the time interval uniformly over all competitors.

\emph{Local tests.}
Put $Y=\sqrt{-f''(t)}$. For a compactly supported $C^1$ test $\psi$,
put $k_i=-\psi$ and $k_j=0$ for $j\ne i$. Apply \eqref{diagtrace}
to $h+\lambda k$. In the square on the left the linear term in
$c_i-c_j$ against $dh_{ij}$ sums to zero, and the remaining square
of $\lambda dk_{ij}+c_i-c_j$ can be dropped. By \eqref{diagsecond}
this gives $0\le Y^2+2\lambda P+\lambda^2 Q$ for all real $\lambda$,
where $P$ is the signed integral sum below and $Q$ the sum of gradient
integrals on the right. Thus $P^2\le Y^2Q$, also when $Q=0$.
Writing $u_j=r_j-r_i$, $z_j=\dot r_j-\dot r_i$ and $\Pi_j$ for
projection onto $u_j^\perp$, we obtain
\[
 \left|\sum_{j\ne i}\int
 [\nabla\psi\cdot\Pi_jz_j-(h_j-h_i)\psi]\,d\mu_{ij}\right|
 \le Y\left(\sum_{j\ne i}\int|\nabla_T\psi|^2\,d\mu_{ij}\right)^{1/2}.
\]
Suppose all separations lie in $[\delta,M]$, $\delta>0$. At centers
$|c|\le M$ use $\psi=\chi/\gamma$ with
$\chi=(1-|x-c|^2/\rho^2)_+^2$, $\rho=\delta/2$.
The right side is at most $B_0Y$ uniformly, since the gradients
are uniformly bounded and $\mu_{ij}^0\le1/(\delta\sqrt{2\pi})$.
On a tie plane through $c$ the integrand including its density becomes
\[
 \frac{\nabla\chi\cdot\Pi_j z_j-\chi\,e_j}{|u_j|},\qquad
 e_j=\dot\beta_j-\dot\beta_i+
       \frac{\Delta_{ij}}{2|u_j|^2}\,u_j\cdot c .
\]
Suppose the only strict interface incident to $i$ in $B(c,\delta)$
is the full intersection with the $ij$ tie plane through $c$.
Its $\mu_{ij}$-mass is bounded below by the area of a radius-$\rho$
disk times $\min_{|x|\le M+\rho}\gamma(x)/M>0$.
Equation \eqref{diagsecond} thus bounds $|\Delta_{ij}|$ by a constant
times $Y$. The integral of the tangential gradient of $\chi$ vanishes
and the disk integral of $\chi$ is fixed and positive. The test
therefore bounds $|e_j|$ and hence $|\dot\beta_j-\dot\beta_i|$ likewise.

Suppose instead $S_a(c)=S_i(c)=S_b(c)$ and the strict interfaces
incident to $i$ in the ball are precisely the two half-disks in the
$ia$ and $ib$ planes cut out respectively by $u_b\cdot(x-c)<0$
and $u_a\cdot(x-c)<0$. Write $u=u_a$, $v=u_b$, $z=z_a$, $y=z_b$
and suppose $J=|u|\,|\Pi_a v|=|v|\,|\Pi_b u|>0$.
Integration on the half-disks gives the gradient contribution
\[
 L\,\Phi,\qquad
 J\Phi=z\cdot\Pi_a v+y\cdot\Pi_b u ,
\]
where $L>0$ is the integral of $\chi$ on the common boundary plane
of dimension $N-2$. This follows from the divergence theorem with outward unit conormals
$\Pi_a v/|\Pi_a v|$ and $\Pi_b u/|\Pi_b u|$. The remaining terms are
bounded by a constant times $|e_a|+|e_b|$.
In fact
\[
 z\cdot v+y\cdot u
 =J\Phi+\frac{u\cdot v}{2}
    \left(\frac{\Delta_{ia}}{|u|^2}+\frac{\Delta_{ib}}{|v|^2}\right).
\]
Since $J\le M^2$ and
$\Delta_{ab}=\Delta_{ia}+\Delta_{ib}-2(z\cdot v+y\cdot u)$,
we get $|\Delta_{ab}|\le B_1
(Y+\sum_{l=a,b}(|\dot\beta_l-\dot\beta_i|+|\Delta_{il}|))$
without dividing by $J$. Choose $K_*$ above $1$, $5B_1$ and the two
full-disk constants. With $A=K_*Y$ each full disk bounds both
quantities by $A$, and the two half-disks give $|\Delta_{ab}|\le K_*A$
when the four side quantities are at most $A$.
These constants depend only on $\delta,M,N$ and the number of labels.

\emph{Uniform geometry.}
Let $ij$ be the other diagonal, so $v_i+v_j=v_a+v_b$.
Realize each competitor in $\mathbb R^m$ and translate one site to
zero. This preserves the squared distances along the whole chord,
hence its value. Connectivity and the edge bounds give $|w_l|\le R_*$
uniformly by summing along paths from the fixed label. Thus $r(t)$
and the normalized prices approach the initial data uniformly as $t\downarrow0$.
Indeed the coercive bound above and bounded costs at zero prices give
compactness. Every subsequential price limit minimizes the initial
objective by continuity and hence equals its unique normalized minimizer.
All four sides are active by local exposure. Each has a full disk
of fixed radius for all sufficiently small $t$, by projecting an
initial strict tie onto the moving plane and retaining the strict
margins against all other labels.
Choose $R>0$ so that all outside labels stay below each of the four
scores on the closed ball of radius $R$ about $(x_0,0)$ for all
sufficiently small $t$. Choose $\delta<R/8$ below the four disk radii
and half the least initial separation. Choose $M$ above the norms of
the disk centers, $|x_0|+R$ and all separations. These choices work
uniformly for $0<t\le T$ after decreasing $T<1/2$.

Put $q=w_i+w_j-w_a-w_b$, $E=(0,\sqrt t\,q)$ and
$\sigma=\beta_i+\beta_j-\beta_a-\beta_b$. Then
$S_i+S_j-S_a-S_b=E\cdot x+\sigma$, with $\sigma(0)=0$.
For both orders $(i,j,a,b)$ and $(a,b,i,j)$ make the following
construction. Move the center $(x_0,0)$ by $-RE/(2|E|)$, or by zero
if $E=0$. The initial scores are unchanged by this move, so the two
moving score differences $S_a-S_i,S_b-S_i$ there tend uniformly to
zero. Their normals have independent limits. Solving the two linear
equations using the inverse of their $2\times2$ Gram matrix therefore
gives a further displacement of norm $<R/8$ enforcing
$S_a(c)=S_i(c)=S_b(c)$, on decreasing $T$ once for both orders.

If $\sigma\le\delta|E|$, throughout $B(c,\delta)$ we have
$E\cdot x+\sigma\le(-R/2+R/8+2\delta)|E|\le0$.
Thus $S_a=S_i>S_b$ forces $S_j<S_i$, and likewise with $a,b$
exchanged. A strict $ij$ tie would contradict $S_i+S_j\le S_a+S_b$.
These are exactly the two required half-disks at $i$.
Otherwise the swapped order satisfies the test since $E,\sigma$
both change sign. It gives $|\Delta_{ij}|\le K_*A$, while
$\delta\sqrt t\,|q|<\sigma$ in the original order.
Expanding squares gives
$\Delta_{ij}+\Delta_{ab}+|q|^2
=\Delta_{ia}+\Delta_{ib}+\Delta_{ja}+\Delta_{jb}$.
In both cases the full disks and the half-disks give
\[
 |\sigma'|\le2K_*Y,\qquad
 |\Delta_{ab}|\le(K_*+4)K_*Y+\frac{\sigma^2}{\delta^2t}.
\]

\emph{Choosing a time.}
For $0<t\le T$, the two secants give
$-2D\le(f(1)-f(t))/(1-t)\le f'(t)\le(f(t)-f(0))/t\le0$.
Integrating $Y^2=-f''$ from $\varepsilon$ to $T$ and sending
$\varepsilon\downarrow0$ gives $\int_0^T Y^2\le2D$. Thus
$|\sigma(t)|\le2K_*\sqrt{2TD}\le8K_*\sqrt D$ by Cauchy--Schwarz
and continuity at zero. At some $t\in(T/2,T)$,
$Y(t)^2\le4D/T$, hence $Y(t)\le(4/T)\sqrt D$.
For $D\le1$, use $D\le\sqrt D$. For $D>1$,
$|\Delta_{ab}|\le (2R_*)^2+d_{ab}(K)$ and $1<\sqrt D$.
Thus \eqref{diagcost} holds with
\[
 C_*=(K_*+4)K_*\,\frac4T+\frac{(8K_*)^2}{\delta^2(T/2)}+(2R_*)^2+d_{ab}(K).
\]
\end{proof}

\begin{corollary}[Cost of a shorter diagonal]\label{gap}
Under the hypotheses of Lemma~\ref{diagopen}, there is $\kappa>0$
depending only on the initial diagram and chosen diagonal such that
\[
 F_p(K)-F_p(H)\ge\kappa[\ell_{ab}(K)-\ell_{ab}(H)]_+^2 .
\]
\end{corollary}
\begin{proof}
Put $p_*=\ell_{ab}(K)>0$. Factoring the difference of the squares gives
$[\ell_{ab}(K)-\ell_{ab}(H)]_+\le|\Delta_{ab}|/p_*\le C_*\sqrt D/p_*$
by \eqref{diagcost}. Thus $\kappa=(p_*/C_*)^2$ suffices.
Applying this argument to each diagonal and adding the inequalities
shows that half the smaller constant works for the sum of the two
squared positive parts.
\end{proof}

\section{Proof of strict curvature}
\begin{proof}[Proof of Theorem~\ref{diagthm}]
At an interior point $s$, a varying active pair gives $f''(s)<0$
directly by \eqref{diagsecond}. Otherwise Lemma~\ref{diagdetect}
supplies a parallelogram with $\Delta_{ab}\ne0$ on a fixed diagonal.
All active lengths stay fixed. For $K_u=(1-u)K_0+uK_1$, apply
Lemma~\ref{diagopen} at $K_s$ with competitor $K_{s+t}$. For every
$-s\le t\le1-s$ it yields
\[
 f(s)-f(s+t)\ge C_*^{-2}\Delta_{ab}^2 t^2 .
\]
Taking symmetric second differences proves $f''(s)<0$ in this case too.

Taylor's formula gives \eqref{diagdeficit}. Continuity at the endpoints
and the strict interior sign give strict concavity on the closed
interval. For \eqref{tangent}, the positive quotient
$[f(s)+f'(s)t-f(s+t)]/t^2$ extends at zero with value $-f''(s)/2>0$,
so its minimum on $[-s,1-s]$ is positive.
\end{proof}

%% file: context.tex
\section{Relation to previous work and conclusion}

\shorthead{Geometric assumptions.}
Alexandrov's uniqueness theorem takes the intrinsic boundary
metric as input \cite[Theorem 3.1]{Izmestiev}. Prescribing vertex
curvatures is also an existence problem \cite{Zilberberg}. In the
Gauss image problem one prescribes measures on directions
\cite{Bertrand,Semenov}. Here the unknown vertices carry scalar masses.
With triangular facets, corresponding edge lengths already fix the
faces, so classical rigidity applies \cite{Whitney,Cauchy}. Winter
\cite[Theorem~4.7 and Corollary~4.14]{Metric} obtains a comparison
with radial constraints and uniqueness in the inscribed class of
fixed combinatorial type. Generic rigidity under edge-length and face-planarity constraints
is studied in \cite[Theorem 1.2]{HSW}. The comparison for Stoker's problem
\cite{Stoker} assumes information on dihedral angles. The public Lean project
\cite{OMA} includes a tetrahedron case and several reductions. Our
proof starts from the common statement and does not assume these
reductions.

\shorthead{Analytic inputs.}
The weighted first-moment problem and the price equations occur in
Zhang~\cite{Zhang}. For equal masses, see also the simplex
first-moment theorem \cite{ZhangEqual} and the small-correlation
stability problem \cite{vanRijn}. The covariance method, its full-rank strict
curvature estimate, and regularity for distinct but possibly dependent
sites are developed in \cite{Cov,Hodge,Quant,LeanPrior}. In particular
the normal term in \eqref{diagsecond} has a full-rank counterpart
in \cite[Theorem 2]{Hodge}. A quantitative estimate along rays
from the identity is formalized in \cite{Ray} under a local curvature
hypothesis for an affine basis. Lu \cite[Proposition 7.1 and Appendix E]{Lu}
gives a comparison with a competing perimeter and a proof of covariance
concavity. For Gaussian partitions and the related spherical comparisons
see \cite{MN,Wang,Xu,Sphere}. Our focus is the pointwise strict sign
on singular chords and the uniform estimate for an inactive diagonal.
Full rank on $\mathbf1^\perp$ can fail everywhere here. For two
spatial lists on $m\ge8$ vertices the sum of the two centered Gram
matrices has rank at most six, less than $m-1$.

\shorthead{The local argument.}
Paired calibrations go back to Lawlor and Morgan~\cite{Lawlor}.
For a minimizing planar cone with all phases present, Futer et al.~\cite[Theorem~2.2 and Remark~2.3]{Futer} give necessity and uniqueness up to translation. In particular a missing
interface has cost at least the distance of its calibration points.
Our estimate uses
a different local test. Polarization of \eqref{diagtrace} on two
half-disks controls the change of a diagonal with zero interface
area. The graph of positive areas is allowed to change along the chord.

\shorthead{Formal check.}
The separate Lean 4.36.0 and Mathlib v4.36.0 supplement checks Theorems~\ref{main}--\ref{diagthm}
and Lemma~\ref{diagdetect}. The geometric targets are \texttt{labelled}
in \texttt{WinterAngularFinal} and \texttt{all\_dimensions\_affine}
in \texttt{WinterAppuiAffine}. The former implies the public target
\cite{OMA}. The analytic results include \texttt{gram\_c2},
\texttt{gram\_continuous\_second}, \texttt{quadratic} and \texttt{gap\_iff}.
Theorems \texttt{WinterTwin.lemma5} and \texttt{WinterTwin.corollary6}
give the two uniform estimates. Neither argument assumes the perimeter
comparison. Here \eqref{diagsupport} follows from weak concavity before
we prove strict curvature. In Lean, \texttt{WinterAppui.strict\_support}
uses an independent proof of strict concavity in \texttt{WinterBridge}.
The proofs of the interface estimate also differ in their treatment
of the Neumann problem. The verification script rebuilds 257 modules
from source and replays their declarations in the Lean kernel.
The file \texttt{Inspect.log} records the statements of the
quantitative estimates. The conditional implication in
\texttt{WinterOpeningLegacy} is separate from the proof of
Corollary~\ref{gap}.

The source archive \texttt{Kanaan-Winter-Lean-v1.zip} (version 1.0.0)
is identified by the following SHA-256 digest (join the two lines).
\par\noindent\begin{tabular}{@{}l@{}}
\texttt{b1e190bc77b6ac53bc232d87a9c736e3}\\
\texttt{cba7e57d39691fb6797977882d256f01}
\end{tabular}\par
\shorthead{Conclusion.}
The labelled data recover every diagonal and hence the intrinsic surface
metric in dimension three. The result gives uniqueness for realizable
data. Deciding existence is a separate problem.

%% file: credits.tex
\paragraph{Contributions and use of AI.}
Daniel Kanaan directed the project, selected Winter's question as a
priority and requested alternative proof strategies, counterexample
searches, tests at deficient rank, formal verification and comparison
with earlier work. OpenAI's ChatGPT developed the mathematical
arguments, drafted most of the text, generated the Lean formalization
and verification scripts, ran checks and assisted with the literature
review. These checks were part of the same AI-assisted research process.

%% file: sources.tex
\begingroup\raggedright\endgroup